\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{para}[theorem]{}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ed}{\operatorname{ed}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\G}{\mathcal G}
\newcommand{\cU}{\mathcal U}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\sZ}{\mathscr Z}
\newcommand{\sL}{\mathscr L}

\title{Essential dimension of principal congruence covers\\
of Shimura varieties}
\author{Mark Kisin\thanks{The author was supported by NSF grant DMS-2502326.}\\[0.4em]
{\small Department of Mathematics, Harvard University}\\
{\small Cambridge, MA 02138, USA}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that the principal congruence cover $S(p)\to S$ of a
Shimura variety is geometrically $p$-incompressible for all
sufficiently large good primes $p$. For varieties of pre-abelian
type, $p>\dim S+3$ suffices. The proof reformulates the
obstruction to compression in \cite{FKW21,FS22} in terms of
the classifying stack $B\mathcal F$ of the finite flat group
scheme governing the local cover. An invariant differential
on the special fibre of $B\mathcal F$ allows us to apply the prismatic
restriction method of \cite{FKW24}.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}

Let $(G,X)$ be a Shimura datum with reflex field $E$. At a prime
$p$ where $G$ is unramified, let $\G/\mathbb Z_p$ be a
reductive model and put
\[
 K_p=\G(\mathbb Z_p),\qquad
 K_p(p)=\ker\bigl(\G(\mathbb Z_p)
                       \longrightarrow\G(\mathbb F_p)\bigr).
\]
For a sufficiently small prime-to-$p$ level $K^p$, set
\[
 S=\operatorname{Sh}_{K^pK_p}(G,X),\qquad
 S(p)=\operatorname{Sh}_{K^pK_p(p)}(G,X),\qquad d=\dim S.
\]
\Needspace{5\baselineskip}
Our main result is the following:
\begin{mainthm}\label{thm:intro-main}
Suppose that $G$ is unramified at $p>d+3$. Then
\begin{equation}\label{eq:main-introduction}
 \ed_p(S(p)/S)=d
\end{equation}
if $(G,X)$ is of pre-abelian type or if $p\gg0$.
\end{mainthm}

Here $\ed_p(S(p)/S)$ denotes the {\em $p$-essential dimension} of the cover $S(p) \rightarrow S$ 
base changed to $\mathbb C.$ Recall that for $T\to Y$ a finite \'{e}tale 
cover of a smooth $\mathbb C$-scheme, its essential dimension at a prime $p$, denoted
$\ed_p(T/Y)$, is the least dimension of a variety from which
this cover can be obtained by rational pullback, after a
generically finite base change of degree prime to $p$.
The cover is \emph{$p$-incompressible} if $\ed_p(T/Y)=\dim Y$.

\begin{definition}\label{def:essential-dimension}
Let $C$ be an algebraically closed field of characteristic zero and
$T$ a torsor under a finite group $\Gamma$ over a field $K/C$.
Its \emph{essential dimension at $p$} is
\[
 \ed_{C,p}(T)=\min\operatorname{trdeg}_C L,
\]
where the minimum runs over finite extensions $K'/K$ of degree prime to
$p$ and subfields $C\subset L\subset K'$ over which $T_{K'}$ descends
as a $\Gamma$-torsor. For a finite cover $T\to Y$ of an integral
$C$-variety with generic fibre a $\Gamma$-torsor, put
$\ed_p(T/Y)=\ed_{C,p}(T_{\kappa(Y)})$, where $\kappa(Y)$ is the
function field of $Y$. For a disconnected base we take the maximum
over its components.
\end{definition}

Descending the underlying finite \'{e}tale algebra gives the same
minimum. If the algebra descends to $L$, its simply transitive
$\Gamma$-actions are parametrized by a finite \'{e}tale $L$-scheme.
The given action over $K'$ therefore descends to a finite extension
of $L$ in $K'$. Taking $K'=L=\kappa(Y)$ gives $\ed_p(T/Y)\leq\dim Y$.

Recall that a Shimura datum is of pre-abelian type if its
adjoint datum is isomorphic to the adjoint datum of a Shimura
datum of Hodge type \cite[Defn.~7.7.1]{MY26}.

We deduce Theorem~\ref{thm:intro-main} by applying the following local result 
(Theorem~\ref{prop:unramified-prismatic} below) 
to a finite flat group scheme $\mathcal  F,$ whose geometric generic fiber is identified 
with $\mathcal U(\mathbb F_p),$ where $\mathcal U$ is a unipotent subgroup of $\G$ associated to the 
$\mu$-ordinary slope filtration. 

\begin{mainthm}\label{thm:intro-specialization}
Let $k$ be an algebraically closed field of characteristic $p$,
and let $\mathcal F/W(k)$ be a finite flat group scheme
whose special fibre $H$ is nilpotent. Suppose that $\mathcal F$
acts freely on a connected smooth affine $W(k)$-scheme $\mathcal X$ with
nonempty special fibre. Put $d=\dim_k\Lie(H)$ and
$\mathcal Y=\mathcal X/\mathcal F$, and let $\overline K$ be an
algebraic closure of $W(k)[1/p]$. If $p>d+3$, then
\[
 \ed_p(\mathcal X_{\overline K}/\mathcal Y_{\overline K})\geq d.
\]
\end{mainthm}

In \cite{FKW21}, the author, together with Farb and Wolfson, used deformation theory
at ordinary points to prove incompressibility of congruence covers.
The later paper \cite{FKW24} uses prismatic cohomology to detect
\'{e}tale cohomology classes that remain nonzero on every dense
open, through the nonvanishing of differential forms. This was used 
to prove incompressibility for a different class of congruence covers. 

Fakhruddin--Saini extended the first method beyond the ordinary
case for certain unitary Shimura varieties \cite{FS22}. They
construct smooth integral models of level covers with free actions
of finite flat group schemes, which may be noncommutative,
and obtain incompressibility by controlling stabilizers after
specialization. Their formulation in terms of finite flat
group actions also motivates the construction below.

Because of the restriction $p>d+3$, Theorem~\ref{thm:intro-main}
does not subsume all the results of \cite{FKW21,FKW24}.
In particular, under their respective hypotheses, the
ordinary-locus results of \cite{FKW21} and the tube-type cases
of \cite[Thm.~3.3.17]{FKW24} impose no dimension-dependent
lower bound on $p$.

To explain the proofs, we begin by sketching a proof of Theorem~\ref{thm:intro-specialization}. 
The key observation is that the infinitesimal obstructions in
\cite{FKW21,FS22} admit a reformulation in terms of the
classifying stack $B\mathcal F$ of the finite flat group scheme
acting on the local cover. This supplies the differential form
needed to apply the prismatic restriction method of
\cite{FKW24}.

Use the notation of Theorem~\ref{thm:intro-specialization}.
Let $e:\Spec k\to H$ be the identity section and $L_{H/k}$
the cotangent complex. The conjugation representation on cohomology
in degree $-1$
\[
 V_H=H^{-1}(e^*L_{H/k})
\]
has dimension $d$. Nilpotence of $H$ gives $V_H$ a filtration
with trivial successive quotients, so its determinant is
trivial. For $d<p$, Totaro's description of the Hodge cohomology of
$BH$ \cite[Thm.~3.1]{Totaro} identifies any generator of
$\bigwedge^dV_H$ with a nonzero class
\[
 \omega_H\in H^0(BH,\bigwedge^dL_{BH/k})
\]
(Lemma~\ref{lem:cotangent-determinant}). Since $\mathcal F$ acts freely on
$\mathcal X$, the quotient map $\mathcal X\to\mathcal Y=\mathcal X/\mathcal F$
is an $\mathcal F$-torsor. Its classifying morphism $f:\mathcal Y\to B\mathcal F$
is smooth because $\mathcal X$ is smooth over $W(k)$.
Consequently, $f_k^*\omega_H$ is a nonzero differential
$d$-form on each component of $\mathcal Y_k$.

The stack $B\mathcal F$ is proper and smooth over $W(k)$,
and its Hodge cohomology groups are finitely generated
$W(k)$-modules. Smooth descent and the comparison theorems
of \cite{KPHodge,KPpris} allow us to extend the prismatic
restriction argument of \cite[\S2.2]{FKW24} to this stack.
Let $C$ be an algebraically closed complete extension of
$W(k)[1/p]$ and set $Y=\mathcal Y_C$. Combining the differential above with this
restriction argument shows, for $p>d+3$, that
\[
 H^d(\mathcal F(C),\mathbb F_p)\longrightarrow
 H^d_{\mathrm{\acute et}}(V,\mathbb F_p)
\]
is nonzero for every dense open $V\subset Y$.
If $\ed_p(\mathcal X_{\overline K}/\mathcal Y_{\overline K})<d$, the
argument of \cite[proof of Prop.~2.3.3]{FKW24} forces this map to
vanish for some $V$. This proves Theorem~\ref{thm:intro-specialization}.

For a Shimura variety of Hodge type, the construction of
$\mathcal F$ can be described using the $\mu$-ordinary
Serre--Tate theory of Shankar--Zhou \cite{SZ21}.
Take $k=\overline{\mathbb F}_p$ and a $\mu$-ordinary point $x$
of the integral model over $W(k)$. Choose a Hodge embedding,
and let $D$ be the $p$-divisible group of the resulting
abelian scheme, with its tensors, on an \'{e}tale neighborhood
$\mathscr U$ of $x$. Let $D_x^{\rm can}/W(k)$ be the canonical
lift of $D_x$. The group scheme $\mathcal F$ consists of the
automorphisms of $D_x^{\rm can}[p]$ that preserve the tensors
and the slope filtration and induce the identity on its
graded object. Consider the scheme
$\mathcal I$ of tensor-preserving isomorphisms
\[
 D_x^{\rm can}[p]\times_{W(k)}\mathscr U\xrightarrow{\sim}D[p].
\]
The group $\mathcal F$ acts freely on $\mathcal I$ by precomposition.
We use the results of Madapusi--Youcis
\cite{MY26} to show that $\mathcal F$ is flat, and that 
after shrinking $\mathscr U$, the scheme
$\mathcal I$ is affine and smooth, with nonempty special 
fibre (Proposition~\ref{prop:isom-model}).
In the unitary PEL case, $\mathcal F$ and $\mathcal I$ appear in the paper of  
Fakhruddin--Saini \cite[Lem.~3.4 and Prop.~3.8, 4.2]{FS22}.

Let $\mathcal P=\mathcal M\ltimes\mathcal U$ be the parabolic in $\G$ preserving
the slope filtration, with Levi subgroup $\mathcal M$ acting on the
graded object. A trivialization of the geometric generic fibre of
$D_x^{\rm can}[p]$ compatible with the tensors and the slope filtration gives
\[
 \mathcal F(C)\simeq\mathcal U(\mathbb F_p)
   =\ker\bigl(\mathcal P(\mathbb F_p)\to\mathcal M(\mathbb F_p)\bigr).
\]
The special fibre $\mathcal F_k$ is nilpotent and
$\dim_k\Lie(\mathcal F_k)=\dim S$; in the ordinary case,
$\mathcal F\simeq\mu_p^{\dim S}$.
On geometric generic fibres, $\mathcal I\to\mathscr U$ is
obtained from $S(p)\to S$ by pullback. 
Applying Theorem~\ref{thm:intro-specialization} to the connected
component of $\mathcal I$ through the identity isomorphism over $x$
then gives $\ed_p(S(p)/S)\geq\dim S$.
The results of Gardner--Madapusi and Madapusi--Youcis
\cite{GM,MY26} extend this construction to arbitrary Shimura
data at all sufficiently large good primes, and to
pre-abelian data at every good prime $p>2$.
We use their formalism in Section~\ref{sec:apertures} to give a
uniform construction of $\mathcal F$ and $\mathcal I$.

\section*{AI use} The ideas in this manuscript were produced by GPT Astra when we asked 
it to prove $p$-incompressibility of congruence covers for arbitrary Shimura varieties. We did no more 
than point out the results of \cite{FKW21} and  \cite{FKW24}, and it came as a pleasant surprise to 
us when Astra combined the ideas in these two papers in the way presented here. The key new idea 
is that one can apply the prismatic techniques of \cite{FKW24} directly to the classifying stack of an 
appropriate group scheme. An initial version of the paper was written by Astra, but this was heavily 
edited by the author for readability and accuracy.

\section{Prismatic restriction for smooth Artin stacks}
\label{sec:prismatic}

\begin{para}
Let $k$ be a perfect field of characteristic $p$. We use
the Breuil--Kisin prism $(A,(E))$, where
\[
 A=W(k)[[u]],\qquad E=u-p,\qquad \varphi(u)=u^p
\]
and $\varphi$ acts on $W(k)$ by Witt-vector Frobenius. Put $A_0=A/p=k[[u]]$.
For a smooth Artin stack $\mathcal B$ of finite presentation over $W(k)$,
let $C_{\mathcal B}$ denote the prismatic cohomology
$R\Gamma_\Delta(\widehat{\mathcal B}/A)$ of its $p$-adic completion
\cite[Defn.~2.2.1 and Lem.~2.2.5]{KPpris}.
Put
\[
 \overline C_{\mathcal B}=C_{\mathcal B}\otimes_A^{\mathbf L}A_0,
 \qquad M^i_{\mathcal B}=H^i(\overline C_{\mathcal B}).
\]
We use the same notation for smooth $p$-adic formal schemes.
The functor $\varphi^*$ denotes extension of scalars along Frobenius
on $A$ or $A_0$. For a $k$-scheme or stack $Z$, write $Z^{(1)}$ for
its pullback along Frobenius on $k$.
\end{para}

\begin{lemma}\label{lem:height-torsion}
Let $M$ be a finite $A_0$-module and let $h\geq0$. Suppose there are
$A_0$-linear maps $\Phi:\varphi^*M\to M$ and $V:M\to\varphi^*M$
whose two composites are multiplication by $u^h$.
If $p>h+1$, then $M$ is free over $A_0$.
\end{lemma}
\begin{proof}
By \cite[Lem.~2.2.1]{FKW24}, $M$ is torsion free, hence free over
the discrete valuation ring $A_0$.
\end{proof}

\begin{lemma}\label{lem:stack-height}
Let $f:Y\to Z$ be a morphism over $W(k)$ between smooth Artin stacks
of finite presentation, or between smooth $p$-adic formal schemes.
For $i\geq0$ there is a map $M_Z^i\to\varphi^*M_Z^i$, functorial in
$Z$, whose two composites with the linearized Frobenius are
multiplication by $u^{i+1}$. If $p>i+2$, the image of
$f^*:M_Z^i\to M_Y^i$ is free over $A_0$ whenever it is finitely
generated. Taking $f=\mathrm{id}_Z$ gives freeness of any finite $M_Z^i$.
\end{lemma}
\begin{proof}
Put $r=i+1$. For a smooth $p$-adic formal $W(k)$-scheme $U$, apply
$\tau_{\leq r}R\Gamma(U_{\mathrm{\acute et}},-)$ to the maps in
\cite[Cor.~15.5]{BS}, using $E^r$ as generator of $(E)^r$. This gives
functorial maps
\[
 \tau_{\leq r}\varphi^*C_U
   \xrightarrow{\ \Phi\ }\tau_{\leq r}C_U
   \xrightarrow{\ V_r\ }\tau_{\leq r}\varphi^*C_U
\]
whose two composites are multiplication by $E^r$.

When $Z$ is an Artin stack, choose a smooth affine hypercover
$U_\bullet\to Z$. Smooth descent gives $C_Z\simeq\operatorname{Tot}C_{U_\bullet}$
\cite[Lem.~2.2.5]{KPpris}. Applying $\tau_{\leq r}\operatorname{Tot}$
to the diagram for $\widehat U_\bullet$ gives the displayed diagram
with $C_U$ replaced by $C_Z$. Indeed, totalization preserves
lower cohomological bounds and commutes with $\varphi^*$ since
$\varphi:A\to A$ is finite free.

Since $A_0=A/p$ has Tor-amplitude $[-1,0]$ over $A$, the map
$\tau_{\leq i+1}C\to C$ induces an isomorphism on
$H^i(-\otimes_A^{\mathbf L}A_0)$ for any $A$-complex $C$. Thus
reducing the diagram modulo $p$ and taking $H^i$ gives both identities,
since $E^r\bmod p=u^r$. By functoriality and flatness of
$\varphi$, the same identities hold on $\operatorname{im}(f^*)$.
The freeness assertions follow from
Lemma~\ref{lem:height-torsion}.
\end{proof}

\begin{para}
Fix an algebraically closed complete extension $C$ of $W(k)[1/p]$
with valuation ring $\mathcal O_C$ and residue field $k_C$.
For a $W(k)$-scheme or stack $Y$, put $Y_C=Y\times_{W(k)}C$ and
write $\widehat Y_C$ for the base change to $C$ of the Raynaud generic
fibre of its $p$-adic completion. For a $C$-scheme $W$, write
$W^{\mathrm{ad}}$ for its analytification.
\end{para}

\begin{definition}
A smooth quasi-compact and quasi-separated Artin stack $\mathcal B$ over
a noetherian ring $R$ is \emph{Hodge-proper} if, for every $j\geq0$,
$R\Gamma(\mathcal B,\bigwedge^j L_{\mathcal B/R})$ is bounded below
with finitely generated cohomology over $R$
\cite[Defn.~1.2.1]{KPpris}. We use derived exterior
powers and cohomological indexing.
\end{definition}

\begin{proposition}\label{lem:stack-detection}
Let $f:Y\to\mathcal B$ be a morphism over $W(k)$, where $Y$ is a smooth
scheme of finite presentation and $\mathcal B$ is a smooth proper
Artin stack of finite presentation. Suppose that a class
\[
 \omega\in H^0\!\left(\mathcal B_k^{(1)},
                 \bigwedge^d L_{\mathcal B_k^{(1)}/k}\right)
\]
pulls back along $f_k^{(1)}$ to a nonzero $d$-form on an irreducible
component of $Y_k^{(1)}$, with $d\geq1$. If $p>d+3$, then for every
dense open $W\subset Y_C$, the map
\[
 H^d_{\mathrm{\acute et}}(\mathcal B_C,\mathbb F_p)
       \longrightarrow H^d_{\mathrm{\acute et}}(W,\mathbb F_p)
\]
induced by $f_C|_W$ is nonzero.
\end{proposition}
\begin{proof}
Since $(f_k^{(1)})^*\omega$ remains nonzero after extension to $k_C$,
we may base change to $W(k_C)\subset\mathcal O_C$ and assume $k=k_C$. As in
\cite[proof of Prop.~2.2.11]{FKW24}, let $D$ be the closure of
$Y_C\setminus W$ in $Y_{\mathcal O_C}$. Since $D_k$ is nowhere dense
in $Y_k$ \cite[Tag 0B2J]{Stacks}, we may choose an affine open
$V\subset Y$ with $V_k\cap D_k=\varnothing$ and
$(f_k^{(1)}|_{V_k^{(1)}})^*\omega\ne0$. Then $\widehat V_C\subset W^{\mathrm{ad}}$.

Following \cite[proof of Prop.~2.2.3]{FKW24}, put
\[
 M=\operatorname{im}\bigl(M^d_{\mathcal B}\xrightarrow{(f|_V)^*}M^d_V\bigr).
\]
As a smooth proper Artin stack over the regular noetherian ring $W(k)$,
$\mathcal B$ is Hodge-proper \cite[Props.~2.2.12 and 2.2.7]{KPHodge}.
By \cite[Cor.~2.4.4]{KPpris}, $C_{\mathcal B}$ has bounded below,
finitely generated cohomology over $A$. Hence the $M^i_{\mathcal B}$
are finite over $A_0$, as is $M$. Since $p>d+3$, we may apply
Lemma~\ref{lem:stack-height} in degrees $d$ and $d+1$ to conclude that
$M$ and $M^{d+1}_{\mathcal B}$ are free over $A_0$.

We first show that $M$ has positive rank. Give $k$ its $A_0$-algebra
structure by $u\mapsto0$ and Frobenius on $k$. For $Z=\mathcal B,V$,
reducing the de Rham comparison for smooth Artin stacks modulo~$p$
gives a functorial isomorphism
$\overline C_Z\otimes^{\mathbf L}_{A_0}k\simeq R\Gamma_{\mathrm{dR}}(Z_k/k)$
\cite[Thm.~0.3.2 and Prop.~2.3.6]{KPpris}. Since $M^{d+1}_{\mathcal B}$
has no $u$-torsion, the edge map
$M^d_{\mathcal B}\otimes_{A_0}k\to H^d_{\mathrm{dR}}(\mathcal B_k/k)$
is an isomorphism. By functoriality of the edge map for
$\widehat V\to\widehat{\mathcal B}$, restriction factors as
\[
 H^d_{\mathrm{dR}}(\mathcal B_k/k)
 \ \xrightarrow{\ \sim\ }\ M^d_{\mathcal B}\otimes_{A_0}k
 \longrightarrow M\otimes_{A_0}k
 \longrightarrow H^d_{\mathrm{dR}}(V_k/k).
\]
For $Z=\mathcal B,V$, the $W_2(k)$-lift $Z\bmod p^2$ splits the
conjugate filtration on $H^d_{\mathrm{dR}}(Z_k/k)$, since $d<p$
\cite[Thms.~1.3.21 and 1.3.23]{KPHodge}. Under the Deligne--Illusie
isomorphism
\[
 H^d_{\mathrm{dR}}(Z_k/k)\simeq
 \bigoplus_{i=0}^d H^{d-i}\!\left(Z_k^{(1)},
                          \bigwedge^i L_{Z_k^{(1)}/k}\right),
\]
restriction on the $i=d$ summand is pullback by $(f_k|_{V_k})^{(1)}$,
by functoriality for $(f|_V)\bmod p^2$. This pullback is nonzero on
$\omega$, so $M$ has positive rank.

It remains to detect this rank in \'{e}tale cohomology. Let
$\mathcal O_C^\flat$ be the tilt of $\mathcal O_C$ and
$C^\flat=\operatorname{Frac}(\mathcal O_C^\flat)$. Choose compatible
$p$-power roots of $p$ and write $p^\flat$ for the resulting element of
$\mathcal O_C^\flat$. Under $A\to A_{\inf}=W(\mathcal O_C^\flat)$,
$u\mapsto[p^\flat]$ and $E\mapsto[p^\flat]-p$, a generator of
$\ker(\theta:A_{\inf}\to\mathcal O_C)$ \cite[Rem.~3.11]{BMS}.
For $Z=\mathcal B,V$,
prismatic base change \cite[Prop.~2.2.13]{KPpris} gives
\[
 D_Z:=\left(R\Gamma_\Delta(\widehat Z_{\mathcal O_C}/A_{\inf})
              \otimes_{\Zp}^{\mathbf L}\mathbb F_p\right)[1/p^\flat]
 \simeq
 \bigl(\overline C_Z\widehat\otimes^{\mathbf L}_{A_0}\mathcal O_C^\flat
        \bigr)[1/p^\flat].
\]
Here $\widehat\otimes^{\mathbf L}$ denotes the derived $u$-completed
tensor product. It is exact on derived $u$-complete $A_0$-modules
\cite[Lem.~2.1.8]{FKW24} and agrees with ordinary base change on
finite $A_0$-modules, as one sees by taking a finite free resolution.
Hence $H^j(D_{\mathcal B})=M^j_{\mathcal B}\otimes_{A_0}C^\flat$,
and the image of $H^d(D_{\mathcal B})\to H^d(D_V)$ is
$M\otimes_{A_0}C^\flat\ne0$.

By \cite[Prop.~4.3.1]{KPpris},
$R\Gamma_{\mathrm{\acute et}}(\widehat Z_C,\mathbb F_p)$ is the
homotopy fibre of $1-\varphi:D_Z\to D_Z$. This gives a natural map
\[
 H^d_{\mathrm{\acute et}}(\widehat Z_C,\mathbb F_p)
       \otimes_{\mathbb F_p}C^\flat\longrightarrow H^d(D_Z).
\]
For $Z=\mathcal B$ this is an isomorphism, as in the proof of
\cite[Lem.~2.1.6]{FKW24}. Indeed, each $H^j(D_{\mathcal B})$ is
finite-dimensional with bijective semilinear Frobenius by
Lemma~\ref{lem:stack-height}. Since $C^\flat$ is algebraically closed,
$H^j(D_{\mathcal B})$ has a basis of fixed vectors and $1-\varphi$
is surjective. Surjectivity in degree $d-1$ identifies
$H^d_{\mathrm{\acute et}}(\widehat{\mathcal B}_C,\mathbb F_p)$
with $H^d(D_{\mathcal B})^{\varphi=1}$.

By functoriality, the nonzero map $H^d(D_{\mathcal B})\to H^d(D_V)$
therefore gives a nonzero restriction from $\widehat{\mathcal B}_C$
to $\widehat V_C$ in \'{e}tale cohomology. Properness identifies
$H^d_{\mathrm{\acute et}}(\mathcal B_C,\mathbb F_p)$ with
$H^d_{\mathrm{\acute et}}(\widehat{\mathcal B}_C,\mathbb F_p)$
\cite[Cor.~3.3.16 and Rem.~4.1.15]{KPpris}. Since
$\widehat V_C\subset W^{\mathrm{ad}}$, this restriction factors
through $H^d_{\mathrm{\acute et}}(W,\mathbb F_p)$, so the map in the
proposition is nonzero, as required.
\end{proof}

\section{Finite flat group schemes and specialization}
\label{sec:specialization}

\begin{para}
Throughout this section $k$ is a perfect field of characteristic $p$.
For a finite flat group scheme $\mathcal F$ over $W(k)$ with special
fibre $H$, we need a differential form on $BH$ to apply
Proposition~\ref{lem:stack-detection} to $B\mathcal F$.
A group scheme is called nilpotent if its
scheme-theoretic lower central series terminates.
\end{para}

\begin{lemma}\label{lem:cotangent-determinant}
Let $H$ be a finite nilpotent group scheme over $k$, and put
$d=\dim_k\Lie(H)$. If $d<p$, there is a class
\[
 \omega_H\in H^0(BH,\bigwedge^dL_{BH/k})
\]
whose pullback along any smooth morphism $f:Y\to BH$ from a nonempty
smooth $k$-scheme is a nonzero $d$-form on $Y$.
\end{lemma}
\begin{proof}
For a finite $k$-group scheme $J$ with identity $e_J:\Spec k\to J$,
let $\ell_J=e_J^*L_{J/k}$ be its co-Lie complex, with the $J$-action
induced by conjugation, and put $V_J=H^{-1}(\ell_J)$.
The local ring of $J$ at $e_J$ is a zero-dimensional complete
intersection \cite[Exp.~VII$_{\mathrm B}$, Cor.~5.5.1]{SGA3}. Hence
$\ell_J$ has Tor-amplitude in $[-1,0]$ and virtual rank zero.
As $H^0(\ell_J)=\Lie(J)^\vee$, we have $\dim_k V_J=\dim_k\Lie(J)$.

In degree zero Totaro's formula \cite[Thm.~3.1]{Totaro} reads
\[
 H^0(BJ,\bigwedge^r L_{BJ/k})
 \simeq H^{-r}(J,\operatorname{Sym}^r\ell_J) \qquad (r\geq 0),
\]
where $\operatorname{Sym}^r\ell_J$ is the derived symmetric power
with its induced $J$-action, and $H^a(J,-)$ denotes degree $a$
cohomology of derived $J$-invariants.
For $r<p$, the symmetrizing idempotent on $\ell_J^{\otimes r}$ acts
on $H^{-r}(\ell_J^{\otimes r})=V_J^{\otimes r}$ by
antisymmetrization, since $V_J$ occurs in degree $-1$. Thus
$H^{-r}(\operatorname{Sym}^r\ell_J)\simeq\bigwedge^r V_J$ as
$J$-modules. Since $\operatorname{Sym}^r\ell_J$ has no cohomology
in lower degrees, taking derived $J$-invariants gives
\[
 H^0(BJ,\bigwedge^r L_{BJ/k})\simeq(\bigwedge^r V_J)^J .
\]

For $J=H$ and $r=d$, the right hand side is $(\det V_H)^H$.
We claim that the conjugation action of $H$ on $V_H$ has a filtration
with trivial successive quotients. This is clear for commutative $H$.
Otherwise put $N=Z(H)$ and $Q=H/N$, and let $i:N\hookrightarrow H$
be the inclusion. Since $H\to Q$ is flat and $N=H\times_{Q,e_Q}\Spec k$,
base change gives $\mathbf L i^*L_{H/Q}\simeq L_{N/k}$. Pulling back
along $e_N$ gives $e_H^*L_{H/Q}\simeq e_N^*L_{N/k}=\ell_N$. Thus the
transitivity triangle for $H\to Q\to\Spec k$ pulls back along $e_H$
to $\ell_Q\to\ell_H\to\ell_N\to\ell_Q[1]$. The resulting long exact
cohomology sequence of $H$-modules contains
\[
 0\longrightarrow V_Q\longrightarrow V_H\longrightarrow V_N
   \longrightarrow\Lie(Q)^\vee .
\]
Conjugation on $V_N$ is trivial, and the action
on $V_Q$ factors through $Q$, whose nilpotency class is smaller.
Induction gives the asserted filtration. Thus $H$ acts trivially on
$\det V_H$. Let $\omega_H$ correspond to a generator of this line.

Since $Y$ is nonempty and $|BH|$ is a point, $f$ is a smooth
surjection. A global $d$-form on $BH$ is therefore a $d$-form on $Y$
whose pullbacks under the two projections $Y\times_{BH}Y\rightrightarrows Y$
agree \cite[\S1]{Totaro}, \cite[Prop.~1.1.4]{KPHodge}.
In particular $f^*\omega_H\ne0$.
\end{proof}

\begin{lemma}
\label{lem:classifying-geometry}
Let $\mathcal F$ be a finite flat group scheme over $W(k)$. Then
$B\mathcal F$ is smooth, proper, and Hodge-proper over $W(k)$.
\end{lemma}
\begin{proof}
The diagonal of $B\mathcal F$ is finite and $\Spec W(k)\to B\mathcal F$
is finite faithfully flat, so $B\mathcal F$ is proper. It is smooth
by \cite[Cor.~A.1.19]{KPpris} applied to the action of
$\mathcal F$ on $\Spec W(k)$. Hodge-properness now follows from
\cite[Props.~2.2.12 and 2.2.7]{KPHodge}.
\end{proof}

\begin{theorem}\label{prop:unramified-prismatic}
Suppose that $k$ is algebraically closed.
Let $\mathcal F$ be a finite flat group scheme over $W(k)$ with
nilpotent special fibre $H$, acting freely on a connected smooth
affine $W(k)$-scheme $\mathcal X$ with nonempty special fibre.
Put $\mathcal Y=\mathcal X/\mathcal F$ and $d=\dim_k\Lie(H)$.
If $p>d+3$, then for every algebraically closed complete extension
$C$ of $W(k)[1/p]$,
\[
 \ed_p(\mathcal X_C/\mathcal Y_C)\geq d .
\]
\end{theorem}
\begin{proof}
Assume $d>0$, the case $d=0$ being immediate. Since $\mathcal F$ is
finite flat and acts freely on the affine scheme $\mathcal X$, the
fppf quotient $\mathcal Y$ is a scheme and
$\mathcal X\to\mathcal Y$ is an $\mathcal F$-torsor
\cite[Tag 07S7]{Stacks}.
Let $f:\mathcal Y\to B\mathcal F$ classify this torsor. Its pullback
along the faithfully flat cover $\Spec W(k)\to B\mathcal F$ is the smooth
morphism $\mathcal X\to\Spec W(k)$. Hence $f$ is smooth, and so is
$\mathcal Y/W(k)$ by Lemma~\ref{lem:classifying-geometry}.

Apply Lemma~\ref{lem:cotangent-determinant} to $H^{(1)}$. The smooth
map $f_k^{(1)}$ pulls $\omega_{H^{(1)}}$ back to a nonzero $d$-form
on every component of $\mathcal Y_k^{(1)}$. By
Lemma~\ref{lem:classifying-geometry} and
Proposition~\ref{lem:stack-detection}, the map
\[
 H^d_{\mathrm{\acute et}}(B\mathcal F_C,\mathbb F_p)
       \longrightarrow H^d_{\mathrm{\acute et}}(W,\mathbb F_p)
\]
is nonzero for every dense open $W\subset\mathcal Y_C$.

As $\mathcal X$ is connected, so is $\mathcal Y$. Its smooth integral
generic fibre is geometrically integral, since a $k$-point of
$\mathcal Y_k$ lifts to $W(k)$ \cite[Tags 0H74 and 0CDW]{Stacks}.
Passing to the generic point of $\mathcal Y_C$ gives a nonzero map
$H^d(\mathcal F(C),\mathbb F_p)\to H^d(\kappa(\mathcal Y_C),\mathbb F_p)$,
since the source is finite dimensional.
By the argument of \cite[proof of Prop.~2.3.3]{FKW24}, a torsor
with this property has $p$-essential dimension at least $d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-specialization}]
Apply Theorem~\ref{prop:unramified-prismatic} with $C$ the completion
of $\overline K$. Extension of scalars from $\overline K$ to $C$
preserves $p$-essential dimension by \cite[2.2.6]{FKW21}.
\end{proof}

\section{Integral models of principal congruence covers}
\label{sec:apertures}

\begin{para}
Finite flat group schemes in this section are not assumed to be commutative.
Let $k$ be a finite field of characteristic $p$ and put $\mathcal O=W(k)$.
Let $\mathcal J$ be a smooth affine group scheme over $\Zp$ with connected
fibres. We index weights so that $\mathbb G_m$ acts on the weight-$i$
summand by $t\mapsto t^{-i}$. Fix a \emph{$1$-bounded} cocharacter
$\lambda:\mathbb G_{m,\mathcal O}\to\mathcal J_{\mathcal O}$, that is,
one whose adjoint weights on $\Lie(\mathcal J_{\mathcal O})$ are at most $1$
\cite[\S1.7 and Setup~3.1.1]{MY26}.
\end{para}

\begin{para}\label{par:apertures}
For a $p$-complete $\mathcal O$-algebra $A$, write $A^{\mathrm{syn}}$
for the syntomification of $\Spf A$, a derived formal stack over $\Spf\Zp$
\cite[\S2.1]{MY26}, and $A^{\mathrm{syn}}_n$ for its derived reduction
modulo $p^n$ ($n\geq1$).

A \emph{$(\mathcal J,\lambda)$-aperture} over $A$ is a $\mathcal J$-torsor
on $A^{\mathrm{syn}}$ of Hodge type $\lambda$. A \emph{level-$n$
$(\mathcal J,\lambda)$-aperture} is a $\mathcal J_{\mathbb Z/p^n\mathbb Z}$-torsor
of the same Hodge type on $A^{\mathrm{syn}}_n$. Hodge type $\lambda$ means
that at each geometric point of $\Spf A$ the associated graded of the Hodge
filtration on the de Rham torsor admits a trivialization in which $\mathbb G_m$
acts by left multiplication through $\lambda$ \cite[Defn.~3.1.3]{MY26}.

Write $\mathrm{BT}^{\mathcal J,\lambda}_n$ for the formal stack of level-$n$
apertures and $\mathrm{BT}^{\mathcal J,\lambda}_\infty
=\varprojlim_n\mathrm{BT}^{\mathcal J,\lambda}_n$ for the stack of apertures.
The level-$n$ truncation of an aperture $Q$ is denoted $Q_n=Q|_{A^{\mathrm{syn}}_n}$.
At any level a subscript $B$ denotes base change along a map $A\to B$ of
$p$-complete $\mathcal O$-algebras.
\end{para}

\begin{lemma}\label{lem:aperture-realization}
A level-$n$ $(\mathcal J,\lambda)$-aperture $Q$ over a $p$-complete
$\mathcal O$-algebra $A$ has an \'{e}tale
realization $Q_{\mathrm{\acute et}}$, a $\mathcal J(\mathbb Z/p^n\mathbb Z)$-torsor
on $\Spec A[1/p]$, functorial in $A$ and compatible with truncation and
extension of structure group. For an aperture $Q$ over $A$ the
torsors $(Q_n)_{\mathrm{\acute et}}$ form a $\mathcal J(\Zp)$-local system
on $\Spec A[1/p]$.
\end{lemma}
\begin{proof}
This is the functor $T_{\mathrm{\acute et}}$ of
\cite[Constr.~3.8.1]{MY26}.
\end{proof}

\begin{para}
An \emph{algebraic level-$n$ $(\mathcal J,\lambda)$-aperture} over an
$\mathcal O$-algebra $A$ is a triple $(Q,L,\alpha)$. Here $Q$
is a level-$n$ $(\mathcal J,\lambda)$-aperture over the derived $p$-adic completion $\widehat A$,
$L$ is a $\mathcal J(\mathbb Z/p^n\mathbb Z)$-torsor on $\Spec A[1/p]$, and
\[
 \alpha:Q_{\mathrm{\acute et}}\xrightarrow{\sim}
                L|_{\Spec\widehat A[1/p]} .
\]
The \'{e}tale realization of $\mathcal A=(Q,L,\alpha)$ is
$\mathcal A_{\mathrm{\acute et}}=L$.
\end{para}

\begin{lemma}\label{lem:aperture-algebraization}
For finite $n$, the stack $\mathrm{BT}^{\mathcal J,\lambda,\mathrm{alg}}_n$
of algebraic level-$n$ apertures is a smooth Artin stack of relative
dimension zero over $\mathcal O$ with affine diagonal of finite
presentation. Its $p$-adic completion is $\mathrm{BT}^{\mathcal J,\lambda}_n$
and its generic fibre is $B\bigl(\mathcal J(\mathbb Z/p^n\mathbb Z)\bigr)$. These
identifications commute with extension of structure group. For
$p$-complete $A$, projection to $Q$ induces an equivalence
$\mathrm{BT}^{\mathcal J,\lambda,\mathrm{alg}}_n(A)\simeq
  \mathrm{BT}^{\mathcal J,\lambda}_n(A)$. Its inverse sends $Q$ to its
\emph{algebraization} $\widetilde Q=(Q,Q_{\mathrm{\acute et}},\mathrm{id})$.
\end{lemma}
\begin{proof}
Algebraicity and the assertion about the diagonal are
\cite[Thm.~4.1.3]{MY26}. The formal and generic identifications
follow from the description by triples
\cite[Constr.~4.1.1 and Rem.~4.1.2]{MY26}.
\end{proof}

\begin{para}\label{par:slope-parabolic}
Suppose now that $\mathcal J=\G$ is reductive, so that $\lambda$ is minuscule.
Choose a maximal torus $\mathcal T_0$ in a Borel subgroup of $\G$, both
over $\Zp$, and take $\lambda$ to be the dominant representative of its
conjugacy class in $\mathcal T_{0,\mathcal O}$. For a cocharacter $\eta$ of $\mathcal T_0$
over a $\Zp$-algebra $R$, write $\mathfrak g_i(\eta)$ for the
weight-$i$ summand of $\Lie(\G_R)$ under $\eta$.
Let $\mathcal P_\eta\subset\G_R$ be the parabolic containing $\mathcal T_{0,R}$
with Lie algebra $\bigoplus_{i\geq0}\mathfrak g_i(\eta)$, and
$\mathcal U_\eta$ its unipotent radical. Put
$d_\lambda=\rk_{\mathcal O}\mathfrak g_1(\lambda)$, the relative dimension
of $\G_{\mathcal O}/\mathcal P_\lambda$.

Let $\varphi$ be arithmetic Frobenius on $X_*(\mathcal T_0)$ and put
$f=[k:\Fp]$. The cocharacter
\[
 \nu=\sum_{a=0}^{f-1}\varphi^a(\lambda)
\]
is defined over $\Zp$ \cite[Setup~3.6.2]{MY26}. For any $\Zp$-algebra $R$,
the $R$-points of the \emph{slope parabolic} $\mathcal P_\nu\subset\G$
are the $g\in\G(R)$ for which $t\mapsto\nu(t)^{-1}g\nu(t)$ extends
from $\mathbb G_{m,R}$ to a morphism $\mathbb A^1_R\to\G_R$.
Evaluation at $t=0$ gives the Levi projection $\mathcal P_\nu\to\mathcal M_\nu=Z_{\G}(\nu)$
with kernel $\mathcal U_\nu$. Since the $\varphi^a(\lambda)$ lie in one
closed Weyl chamber, every root orthogonal to $\nu$ is orthogonal to
$\lambda$. Thus $\lambda$ is central in $\mathcal M_{\nu,\mathcal O}$.
It is $1$-bounded in $\mathcal P_\nu$ by restriction from $\G$.
\end{para}

\begin{para}
At finite or infinite level, a $(\G,\lambda)$-aperture over an
algebraically closed extension of $k$ is \emph{$\lambda$-ordinary}
if it is induced along $\mathcal M_\nu\hookrightarrow\G$ from an
$(\mathcal M_\nu,\lambda)$-aperture of the same level. Write
$\mathrm{BT}^{\G,\lambda,\mathrm{ord}}_n\subset\mathrm{BT}^{\G,\lambda}_n$
for the locus of apertures $Q$ over $A$ such that $Q_\kappa$ is
$\lambda$-ordinary for every geometric point $\Spec\kappa\to\Spf A$.

For a level-$n$ aperture $Q$ over $A$, $\Aut(Q)$ is the sheaf on
$\Spf A$ assigning to a $p$-nilpotent $A$-algebra $B$ the automorphisms
of the torsor $Q_B$ on $B^{\mathrm{syn}}_n$. For an algebraic aperture
over $A$ we take the automorphism sheaf on $\Spec A$.
Given $Q_M\in\mathrm{BT}^{\mathcal M_\nu,\lambda}_n(A)$, put
$Q_P=Q_M\times^{\mathcal M_\nu}\mathcal P_\nu$. Let $F_{\nu,Q_M}(n)$ be the kernel of
$\Aut(Q_P)\to\Aut(Q_M)$ induced by $\mathcal P_\nu\to \mathcal M_\nu$. Then
\[
 F_{\nu,Q_M}(n)(B)=
 \Gamma\bigl(B^{\mathrm{syn}}_n,\,Q_{M,B}\times^{\mathcal M_\nu}\mathcal U_\nu\bigr),
\]
where $\mathcal M_\nu$ acts on $\mathcal U_\nu$ by conjugation
(see \cite[proof of Prop.~3.6.8, after~(3.6.8.1)]{MY26}). As $Q_M$ varies,
these kernels define a group sheaf $F_\nu(n)$ over
$\mathrm{BT}^{\mathcal M_\nu,\lambda}_n$.
\end{para}

\begin{lemma}\label{lem:ordinary-apertures}
For finite $n$ the Levi stack $\mathrm{BT}^{\mathcal M_\nu,\lambda}_n$ is
\'{e}tale over $\Spf\mathcal O$ and is noncanonically isomorphic
to $B\bigl(\mathcal M_\nu(\mathbb Z/p^n\mathbb Z)\bigr)$ over this base.
Extension of structure group from $\mathcal P_\nu$ to $\G$
identifies $\mathrm{BT}^{\mathcal P_\nu,\lambda}_n$ with the open substack
$\mathrm{BT}^{\G,\lambda,\mathrm{ord}}_n$. Via the projection
$\mathcal P_\nu\to \mathcal M_\nu$, the stack $\mathrm{BT}^{\mathcal P_\nu,\lambda}_n$ is the
classifying stack of $F_\nu(n)$ over $\mathrm{BT}^{\mathcal M_\nu,\lambda}_n$.
The section induced by $\mathcal M_\nu\hookrightarrow \mathcal P_\nu$ classifies the
trivial $F_\nu(n)$-torsor.
For an algebraically closed extension $\kappa$ of $k$, reduction gives an equivalence
\[
 \mathrm{BT}^{\mathcal M_\nu,\lambda}_\infty(W(\kappa))
     \xrightarrow{\sim}\mathrm{BT}^{\mathcal M_\nu,\lambda}_\infty(\kappa).
\]
\end{lemma}
\begin{proof}
The finite-level assertions are \cite[Props.~3.6.8 and 3.6.12]{MY26}.
Formal \'{e}taleness gives the reduction equivalence at each finite
level, hence also in the inverse limit. Extending the resulting
Levi lift to $\G$ gives the canonical lift of a $\lambda$-ordinary
aperture \cite[Defn.~3.6.18]{MY26}.
\end{proof}

\begin{lemma}\label{lem:finite-flat-aperture-input}
For finite $n$, $F_\nu(n)$ is finite flat over
$\mathrm{BT}^{\mathcal M_\nu,\lambda}_n$. The $\nu$-weight filtration of $\mathcal U_\nu$
induces a central filtration on $F_\nu(n)$ by finite flat subgroups.
For $i>0$ $ \text{\rm gr}^i F_\nu(n)$ is a truncated
Barsotti--Tate group of level $n$ with geometrically connected 
special fibres, and 
\[
 h_i:= \text{\rm ht\,} \text{\rm gr}^i F_\nu(n) = \rk_{\Zp}\mathfrak g_i(\nu),\qquad
 d_i:= \rk\Lie\bigl((\text{\rm gr}^i F_\nu(n))_k\bigr)=  \rk_{\mathcal O}\bigl((\mathfrak g_i(\nu)\otimes_{\Zp}\mathcal O)
                              \cap\mathfrak g_1(\lambda)\bigr)
\]
with the intersection taken in $\Lie(\G_{\mathcal O})$. In particular,
$\sum_{i>0}h_i=\dim\mathcal U_{\nu,\Fp}$ and $\sum_{i>0}d_i=d_\lambda$.
\end{lemma}
\begin{proof}
The filtration and its Barsotti--Tate quotients are constructed in
\cite[Rem.~3.6.6, Lem.~3.6.7 and Prop.~3.6.8]{MY26}. For $i\geq1$, write
$\cU_{\geq i}\subset\cU_\nu$ for the subgroup generated, after an
unramified splitting extension, by the root groups of $\nu$-weight
at least $i$. For a $p$-complete $\mathcal O$-algebra $A$ and
$Q_M\in\mathrm{BT}^{\cM_\nu,\lambda}_n(A)$, put $F=F_{\nu,Q_M}(n)$.
The induced filtration on $F$ is given by
\[
 F_{\geq i}(B)=
 \Gamma\bigl(B^{\mathrm{syn}}_n,\,
              Q_{M,B}\times^{\cM_\nu}\cU_{\geq i}\bigr)
\]
for every $p$-nilpotent $A$-algebra $B$. The commutator map
$\cU_{\geq i}\times\cU_{\geq j}\to\cU_{\geq i+j}$ is
$\cM_\nu$-equivariant, so taking sections gives
$[F_{\geq i},F_{\geq j}]\subset F_{\geq i+j}$.
Since $F_{\geq1}=F$, the filtration is central.

Over an algebraically closed extension $\kappa$ of $k$, the proof of
\cite[Lem.~3.6.7]{MY26} shows that the $i$-th quotient is connected
and that its Dieudonn\'e module has underlying $W_n(\kappa)$-module
$W_n(\kappa)\otimes_{\Zp}\mathfrak g_i(\nu)$. The height of the quotient is
the rank of this module, and its dimension is the multiplicity of the Hodge
character $t\mapsto t^{-1}$ of $\lambda$ on $\mathfrak g_i(\nu)\otimes_{\Zp}\mathcal O$
\cite[Thm.~11.3.3]{GM}. The first sum is the $\Zp$-rank of $\Lie(\mathcal U_\nu)$.
For the second, each root of $\lambda$-weight one has positive
$\nu$-weight since the conjugates of $\lambda$ lie in one closed
Weyl chamber.
\end{proof}

\begin{para}\label{par:group-zips}
Let $R$ be a $k$-algebra, and let $F_R$ denote the absolute Frobenius
of $\Spec R$. A \emph{$\G$-zip of type $\lambda$} over $R$ consists
of a $\G_R$-torsor $E$, reductions $E^-\subset E$ and $E^+\subset E$
to $\cP_{-\lambda,R}$ and $\cP_{\varphi(\lambda),R}$, respectively, and
an isomorphism
\[
 \alpha:F_R^*(E^-/\cU_{-\lambda,R})
       \xrightarrow{\sim}E^+/\cU_{\varphi(\lambda),R}
\]
of torsors under the centralizer $Z_{\G_R}(\varphi(\lambda))$
\cite[Defn.~3.5.2]{MY26}.
For a level-one $(\G,\lambda)$-aperture $Q$ over $R$, write $Z_Q$
for its associated $\G$-zip, whose reductions $E^-$ and $E^+$
are the Hodge and conjugate parabolic reductions
\cite[Prop.~3.5.5]{MY26}.
\end{para}

\begin{lemma}\label{lem:lau-subgroup}
Let $Q$ be a level-one $(\G,\lambda)$-aperture over an algebraically
closed extension $\kappa$ of $k$. Then
$L_Q=\ker(\Aut(Q)\to\Aut(Z_Q))$ is a finite commutative
$\kappa$-group scheme killed by relative Frobenius, with
$\dim_\kappa\Lie(L_Q)=d_\lambda$.
\end{lemma}
\begin{proof}
Let $\sZ$ be the stack of $\G$-zips of type $\lambda$ over $k$.
By \cite[Thm.~E and proof of Thm.~9.3.2]{GM}, the morphism
$\pi:(\mathrm{BT}^{\G,\lambda}_1)_k\to\sZ$ is a gerbe banded by
a finite flat commutative group scheme $\sL$ over $\sZ$, called the
Lau group scheme, which is killed by relative Frobenius.
For the point $z_Q:\Spec\kappa\to\sZ$ represented by $Z_Q$, the banding
identifies $L_Q$ with $z_Q^*\sL$.

Let $E^-$ be the $\cP_{-\lambda,\kappa}$-reduction in $Z_Q$, and put
\[
 N=\left(E^-\times^{\cP_{-\lambda,\kappa}}
       \bigl(\Lie(\G_\kappa)/\Lie(\cP_{-\lambda,\kappa})\bigr)\right)^\vee.
\]
The $F$-zip associated to $Z_Q$ by the cotangent representation
$\Lie(\G_\kappa)^\vee[-1]$ has first Hodge-filtration step $N[-1]$.
The construction of $\sL$ in \cite[Constr.~8.5.4 and Thm.~8.5.5]{GM},
together with \cite[Constr.~7.2.1 and Cor.~7.2.3]{GM}, gives
$\rk_\kappa L_Q=p^{\dim_\kappa N}$.
Since $L_Q$ is killed by relative Frobenius,
$\rk_\kappa L_Q=p^{\dim_\kappa\Lie(L_Q)}$. Hence
\[
 \dim_\kappa\Lie(L_Q)=\dim_\kappa N
     =\dim(\G_\kappa/\cP_{-\lambda,\kappa})=d_\lambda.
\]
\end{proof}

\begin{lemma}\label{lem:aperture-group}
Let $Q_M$ be a level-one $(\cM_\nu,\lambda)$-aperture over an
algebraically closed extension $\kappa$ of $k$, and put
$H=F_{\nu,Q_M}(1)$. Then $H$ is infinitesimal and nilpotent,
and $\dim_\kappa\Lie(H)=d_\lambda$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:finite-flat-aperture-input}, $H$ has a central
filtration with finite connected successive quotients. Hence $H$ is
nilpotent and infinitesimal. Left exactness of $\Lie$ gives
\[
 \dim_\kappa\Lie(H)\leq\sum_{i>0}d_i=d_\lambda.
\]

For the reverse inequality, put $Q=Q_M\times^{\cM_\nu}\G$.
By Lemma~\ref{lem:ordinary-apertures}, $H$ is the kernel of
$\Aut(Q)\to\Aut(Q_M)$. The target is \'{e}tale and $L_Q$ is
connected, so $L_Q\subset H$. Lemma~\ref{lem:lau-subgroup} gives
$d_\lambda=\dim_\kappa\Lie(L_Q)\leq\dim_\kappa\Lie(H)$.
\end{proof}

\begin{para}\label{par:shimura-application}
Let $(G,X)$ and $\G$ be as in Section~\ref{sec:introduction}, and fix a
place $v\mid p$ of the reflex field $E$. Since $E_v/\Qp$ is unramified,
we take $\mathcal O=\mathcal O_{E_v}$ and $k$ to be its residue field.

A $\mathbb Q$-torus is \emph{cuspidal} if it is isogenous to the product of a
$\mathbb Q$-split torus and a torus anisotropic over $\mathbb R$.
Let $Z(G)^{\mathrm{ac}}$ be the smallest $\mathbb Q$-subtorus
$Z'\subset Z(G)^\circ$ such that $Z(G)^\circ/Z'$ is cuspidal, and put
$G_c=G/Z(G)^{\mathrm{ac}}$ \cite[Defns.~6.1.1 and 6.1.4]{MY26}.
The quotient of $\G$ by the schematic closure of $Z(G)^{\mathrm{ac}}_{\Qp}$
is a reductive $\Zp$-model $\G_c$ of $G_{c,\Qp}$ \cite[Setup~6.3.2]{MY26}.

Apply \ref{par:slope-parabolic}--\ref{lem:aperture-group} to $\G_c$
with $\lambda$ the dominant representative of the image
of $-\mu_v$ in $G_c$, where $\mu_v$ is the Hodge cocharacter at $v$
\cite[Setup~6.4.1]{MY26}. As $G^{\mathrm{ad}}=G_c^{\mathrm{ad}}$,
the compact dual of $X$ has dimension $d_\lambda=\dim S=d$.
For this pair we call a $\lambda$-ordinary aperture $\mu$-ordinary.
To construct the free action required by Theorem~\ref{prop:unramified-prismatic},
we compare at level one the aperture on the integral model of $S$
in Hypothesis~\ref{hyp:integral-model} with the canonical lift of its fibre at
a $\mu$-ordinary point.

Take $K^p$ neat, and put $K=K^pK_p$, $K'=K^pK_p(p)$,
$Z_K=Z(G)(\mathbb Q)\cap K$ and $\Delta=K/(K'Z_K)$.
\end{para}

\begin{lemma}\label{lem:canonical-cover}
The cover $S(p)\to S$ is a torsor under $\Delta$.
The reduction modulo $p$ of the canonical $\G_c(\Zp)$-local system
on $S$ is the $\G_c(\mathbb F_p)$-torsor
\[
 T=S(p)\times^\Delta \G_c(\mathbb F_p),
\]
where $\Delta\to \G_c(\mathbb F_p)$ is induced by projection to $K_p$
followed by $\G(\Zp)\to \G_c(\mathbb F_p)$.
In particular $\ed_p(T/S)\leq\ed_p(S(p)/S)$.
\end{lemma}
\begin{proof}
By \cite[Lem.~6.1.6 and Constr.~6.1.7]{MY26},
the Shimura tower is a pro-torsor under $K/\overline{Z_K}$, with
finite quotient $S(p)$ of group $\Delta$. Neatness gives
$Z_K\subset Z(G)^{\mathrm{ac}}(\mathbb Q)$, so the composite
$K\to\G(\Zp)\to \G_c(\Zp)$ factors through
$K/\overline{Z_K}$. Extension of structure group by this map gives the
canonical local system. Modulo $p$ the map kills $K'$, giving the
stated homomorphism from $\Delta$. Thus $T$ is the quotient of
$S(p)\times \G_c(\mathbb F_p)$ by $(s,g)\cdot\delta
=(s\delta,\bar\delta^{-1}g)$, where $\bar\delta$ is the image of
$\delta$. Any descent of the $\Delta$-torsor induces one of $T$.
\end{proof}

\begin{hypothesis}\label{hyp:integral-model}
The variety $S$ admits a smooth integral canonical model
$\mathscr S/\mathcal O_{E,(v)}$ in the sense of
\cite[Defn.~6.5.2]{MY26}. Write $\widehat{\mathscr S}$ for its
$p$-adic completion. The aperture $\mathscr Q$ of the integral model
is a $\G_c$-torsor of Hodge type $\lambda$ on
$(\widehat{\mathscr S})^{\mathrm{syn}}$. Its \'{e}tale realization on
the generic fibre of $\widehat{\mathscr S}$ is identified with the
restriction of the canonical local system of Lemma~\ref{lem:canonical-cover}.
Glue $\mathscr Q_1$ to
$T|_{S_{E_v}}$ by this identification modulo $p$, and let
\[
 q:\mathscr S_{\mathcal O_{E_v}}\longrightarrow
                  \mathrm{BT}^{\G_c,\lambda,\mathrm{alg}}_1
\]
classify the resulting algebraic aperture $\widetilde{\mathscr Q}_1$.
The $p$-adic completion of $q$ is smooth, and the special fibre of
$\mathscr S$ contains a $\mu$-ordinary point.
\end{hypothesis}

\begin{para}
For a complete discretely valued extension $F/E_v$ with perfect
residue field, a point $y\in S(F)$ extends to an $\mathcal O_F$-point of $\mathscr S$
if and only if the canonical $\G_c(\Zp)$-local system at $y$ is
crystalline \cite[Defn.~1.1.4(2)]{MY26}. The locus where
$\mathscr Q$ is $\mu$-ordinary is open and dense in the geometric
special fibre of $\mathscr S$ \cite[Thm.~I(1)]{MY26}.
\end{para}

\begin{proposition}\label{prop:integral-input}
For $(G,X)$ of pre-abelian type, Hypothesis~\ref{hyp:integral-model}
holds at every good prime $p>2$ if $K^p$ is sufficiently small.
For an arbitrary fixed Shimura datum it holds at all sufficiently
large good primes with sufficiently small prime-to-$p$ level.
\end{proposition}
\begin{proof}
The integral models exist by \cite[Thm.~C]{MY26} in the pre-abelian
case and by \cite[Thm.~D]{MY26} for $p$ sufficiently large.
In both cases \cite[Thm.~H]{MY26} gives smoothness
and surjectivity of $\widehat{\mathscr S}\to\mathrm{BT}^{\G_c,\lambda}_1$.
Its image therefore meets the $\mu$-ordinary locus.
\end{proof}

\begin{para}
Assume Hypothesis~\ref{hyp:integral-model}. Let $k$ now denote an algebraically
closed extension of the residue field at $v$, and put $K_0=W(k)[1/p]$.
Use the unique lift $\mathcal O_{E_v}\hookrightarrow W(k)$ of the
residue field embedding. Fix a $\mu$-ordinary point $x\in\mathscr S(k)$
and write $\mathscr Q_x=x^*\mathscr Q$ for the aperture over $k$.

Choose an $(\mathcal M_\nu,\lambda)$-aperture $Q_M^0$ over $k$ and an
isomorphism $Q_M^0\times^{\mathcal M_\nu}\G_c\simeq\mathscr Q_x$.
Lemma~\ref{lem:ordinary-apertures} gives a unique lift $Q_M$ over
$W(k)$ with specified reduction $Q_{M,k}\simeq Q_M^0$. Set
\[
 Q_P=Q_M\times^{\mathcal M_\nu}\mathcal P_\nu,\qquad
 Q^{\mathrm{can}}=Q_M\times^{\mathcal M_\nu}\G_c,\qquad
 \mathcal F=F_{\nu,Q_{M,1}}(1).
\]
Thus $Q^{\mathrm{can}}$ is the canonical lift of $\mathscr Q_x$.
By Lemma~\ref{lem:finite-flat-aperture-input}, $\mathcal F$ is finite
flat over $\Spf W(k)$. Its coordinate Hopf algebra is finite free
over $W(k)$ and defines a finite flat group scheme over $\Spec W(k)$,
also denoted by $\mathcal F$.

Let $U\to\mathscr S_{W(k)}$ be an \'{e}tale neighborhood of $x$
with a chosen lift of $x$ to $U(k)$. Pull back
$\widetilde{\mathscr Q}_1$ from $\mathscr S_{\mathcal O_{E_v}}$ and
$\widetilde Q^{\mathrm{can}}_1$ from $\Spec W(k)$ to $U$, and put
\[
 \mathcal I=\operatorname{Isom}_U
     \bigl(\widetilde Q^{\mathrm{can}}_{1,U},
                      \widetilde{\mathscr Q}_{1,U}\bigr).
\]
\end{para}

\begin{proposition}\label{prop:isom-model}
One can choose $U$ connected and affine so that $\mathcal I$ is
affine and smooth over $W(k)$ and has a $k$-point above $x$.
Precomposition gives a free right action of $\mathcal F$ on
$\mathcal I$. For an algebraically closed extension $C/K_0$, a
trivialization of $\widetilde Q^{\mathrm{can}}_{1,\mathrm{\acute et}}$
over $C$ identifies $\mathcal I_C\to U_C$ with the pullback of
the canonical $\G_c(\mathbb F_p)$-torsor $T\to S$.
\end{proposition}
\begin{proof}
Put $\mathcal B=(\mathrm{BT}^{\G_c,\lambda,\mathrm{alg}}_1)_{W(k)}$.
The map $q_{W(k)}|_U:U\to\mathcal B$ classifies
$\widetilde{\mathscr Q}_{1,U}$. Its fibre over the $W(k)$-point of
$\mathcal B$ defined by $\widetilde Q^{\mathrm{can}}_1$ is
\[
 \mathcal I=U\times_{\mathcal B}\Spec W(k).
\]
The locally finitely presented morphism $q_{W(k)}$ has smooth
$p$-adic completion by Hypothesis~\ref{hyp:integral-model}, so it
is smooth near $x$ by the formal criterion for smoothness. Choose
$U$ connected and affine in the smooth locus. Then $\mathcal I$ is
smooth over $W(k)$ by base change and affine over $U$ since
$\mathcal B$ has affine diagonal. Truncating $Q^{\mathrm{can}}_k
\simeq\mathscr Q_x$ at level one gives the required $k$-point.

Over $\Spf W(k)$, extension of structure group identifies
$\Aut(Q_{P,1})$ with $\Aut(Q^{\mathrm{can}}_1)$ by
Lemma~\ref{lem:ordinary-apertures}. The kernel $\mathcal F$ of
$\Aut(Q_{P,1})\to\Aut(Q_{M,1})$ is closed, since the target is
finite \'{e}tale. Put $A=\mathcal O(\mathcal F)$. The universal
element of $\mathcal F$ over $\Spf A$ acts on $Q_{P,1,A}$ and induces
the identity on $Q_{M,1,A}$. Both $A$ and $A\otimes_{W(k)}A$ are
$p$-adically complete. By Lemma~\ref{lem:aperture-algebraization},
algebraizing this automorphism over $\Spec A$ gives a map
$\mathcal F\to\Aut(\widetilde Q_{P,1})$. Full faithfulness over
$A\otimes_{W(k)}A$ shows that the map respects multiplication. The
induced action on $\widetilde Q_{M,1}$ is trivial. Extension to
$\G_c$ gives a homomorphism
$\mathcal F\to\Aut(\widetilde Q^{\mathrm{can}}_1)$. The map on
coordinate rings is surjective modulo $p$ by the closed immersion on
formal completions, hence surjective by Nakayama's lemma since $A$
is finite over $W(k)$. For any $U$-scheme $V$ an isomorphism
$\alpha\in\mathcal I(V)$ thus satisfies $\alpha\circ g=\alpha$ only
for $g=1$ in $\mathcal F(V)$. This proves freeness.

By Hypothesis~\ref{hyp:integral-model} the \'{e}tale realization of
$\widetilde{\mathscr Q}_{1,U_C}$ is $T|_{U_C}$. Since
$\mathcal B_C=B\bigl(\G_c(\mathbb F_p)\bigr)$, evaluation at
$t\in\widetilde Q^{\mathrm{can}}_{1,\mathrm{\acute et}}(C)$ gives
\[
 \mathcal I_C\xrightarrow{\sim}T|_{U_C},\qquad
 \alpha\longmapsto\alpha_{\mathrm{\acute et}}(t).
\]
For $g\in\mathcal F(C)$ let $\bar g\in \G_c(\mathbb F_p)$ be determined
by $g_{\mathrm{\acute et}}(t)=t\bar g$. Evaluation carries
precomposition by $g$ to right multiplication by $\bar g$.
\end{proof}

\begin{lemma}\label{lem:generic-aperture-group}
A point of the Levi torsor $\widetilde Q_{M,1,\mathrm{\acute et}}$
over an algebraically closed extension $C/K_0$ identifies
$\mathcal F(C)$ with the subgroup
\[
 \mathcal U_\nu(\mathbb F_p)
      =\ker\bigl(\mathcal P_\nu(\mathbb F_p)\longrightarrow
                        \mathcal M_\nu(\mathbb F_p)\bigr)
\]
of $\G_c(\mathbb F_p)$. In particular
$\rk_{W(k)}\mathcal F=p^{\dim\mathcal U_{\nu,\Fp}}$.
\end{lemma}
\begin{proof}
The Levi point trivializes the \'{e}tale realizations of $Q_{P,1}$
and $Q^{\mathrm{can}}_1$ by extension of structure group. Since the
action of $\mathcal F$ on $\widetilde Q_{P,1}$ induces the identity on
$\widetilde Q_{M,1}$,
Proposition~\ref{prop:isom-model} gives an injection of $\mathcal F(C)$
into the displayed kernel. The generic fibre of $\mathcal F$ is
\'{e}tale, so Lemma~\ref{lem:finite-flat-aperture-input} gives
\[
 \lvert\mathcal F(C)\rvert=\rk_{W(k)}\mathcal F
       =p^{\sum_{i>0}h_i}=p^{\dim\mathcal U_{\nu,\Fp}}.
\]
Since the special fibre of $\mathcal U_\nu$ is split unipotent, its group of
$\mathbb F_p$-points has the same order. Thus the injection is onto.
\end{proof}

\begin{para}
Translating the chosen point of $\widetilde Q_{M,1,\mathrm{\acute et}}(C)$
on the right by $m\in \mathcal M_\nu(\mathbb F_p)$ conjugates the isomorphism
$\mathcal F(C)\simeq \mathcal U_\nu(\mathbb F_p)$ by $m^{-1}$. Thus over $K_0$ one has
\[
 \mathcal F_{K_0}\simeq
 \widetilde Q_{M,1,\mathrm{\acute et}}\times^{\mathcal M_\nu(\mathbb F_p)}
 \mathcal U_\nu(\mathbb F_p).
\]
Let $\pi:\G\to\G_c$ be the quotient morphism and put
$\cP=\pi^{-1}(\cP_\nu)\subset\G$. Since $\ker\pi$ is central,
$\pi$ identifies the unipotent radical $\cU$ of $\cP$ with
$\cU_\nu$. Hence $\mathcal F(C)$ identifies with the subgroup
$\cU(\mathbb F_p)\subset\G(\mathbb F_p)$, up to conjugacy.

In the ordinary case $\varphi(\lambda)=\lambda$, so
$\mathcal P_\nu=\mathcal P_\lambda$. Every root of $\mathcal U_\lambda$ has $\lambda$-weight
one, so the filtration of Lemma~\ref{lem:finite-flat-aperture-input}
is concentrated in a single weight. Thus $\mathcal F$ is a
level-one Barsotti--Tate group of height and dimension $d$. Its Cartier
dual is \'{e}tale and hence constant over the strictly henselian ring
$W(k)$, so $\mathcal F\simeq\mu_p^d$.
For the Siegel datum of genus $g$, $\mathcal P_\lambda$ is the Siegel parabolic.
In a symplectic basis adapted to the slope filtration,
\[
 \mathcal U_\lambda(\mathbb F_p)=
 \left\{\begin{pmatrix} I_g & B \\ 0 & I_g \end{pmatrix}
      \ \middle|\ B\in\operatorname{Mat}_g(\mathbb F_p),\
                    B=B^{\mathsf t}\right\}.
\]
For $g=1$ the parabolic is a Borel and $\mathcal F(C)$ identifies
with its order-$p$ unipotent subgroup.
\end{para}

\section{\texorpdfstring{$p$}{p}-incompressibility of principal congruence covers}
\label{sec:shimura-proof}

\begin{theorem}\label{thm:general-prismatic}
Assume Hypothesis~\ref{hyp:integral-model} at a good prime $p$.
If $p>\dim S+3$, then for every geometric connected component $S^0$ of $S$,
\[
 \ed_p(S(p)|_{S^0}/S^0)\geq\dim S.
\]
\end{theorem}
\begin{proof}
Fix $C=\mathbb C_p$, $k=\overline{\mathbb F}_p$, $K_0=W(k)[1/p]$,
with the embeddings determined by $v$. The cover and the geometric
connected components of $S$ are defined over $\overline{\mathbb Q}$,
so we may compute the $p$-essential dimension on each component
over $C$ \cite[2.2.6]{FKW21}.

Fix a component $S^0$ of $S_C$. It contains a CM point, which extends
to $\mathscr S$ by \cite[Lem.~7.1.9]{MY26}. By smoothness, $S^0$ is
therefore the geometric generic fibre of a connected component
$\mathscr S^0$ of $\mathscr S_{W(k)}$ with nonempty special fibre.
The $\mu$-ordinary locus is dense in $\mathscr S^0_k$ by
\cite[Thm.~I(1)]{MY26}; choose $x\in\mathscr S^0(k)$ in this locus.

Apply Proposition~\ref{prop:isom-model} at $x$, and let $\mathcal I_0$
be the connected component of $\mathcal I$ containing the distinguished
$k$-point above $x$. By Lemma~\ref{lem:aperture-group}, $\mathcal F_k$
is infinitesimal and nilpotent, with $\dim_k\Lie(\mathcal F_k)=d$;
in particular, $\mathcal F$ preserves $\mathcal I_0$.
Applying Theorem~\ref{prop:unramified-prismatic} to $\mathcal I_0$
and using Proposition~\ref{prop:isom-model} and
Lemma~\ref{lem:canonical-cover} gives
\[
 d\leq\ed_p(T|_{S^0}/S^0)\leq\ed_p(S(p)|_{S^0}/S^0).
\]
\end{proof}

\begin{corollary}\label{cor:preabelian}
For a Shimura datum of pre-abelian type, the principal congruence
cover is geometrically $p$-incompressible at each good prime
$p>\dim S+3$ with sufficiently small prime-to-$p$ level.
\end{corollary}
\begin{proof}
Since $p>2$, Proposition~\ref{prop:integral-input} supplies the
integral model required by Theorem~\ref{thm:general-prismatic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-main}]
The pre-abelian case is Corollary~\ref{cor:preabelian}. For a fixed
Shimura datum, take $p$ sufficiently large for
Proposition~\ref{prop:integral-input} and for $p>\dim S+3$, and apply
Theorem~\ref{thm:general-prismatic}.
\end{proof}

\begin{remark}
The further restriction on $p$ for data outside pre-abelian type
enters through the construction of the integral model by spreading out
in \cite[Thm.~D and Rem.~1.1.8]{MY26}, as in the work of
Bakker--Shankar--Tsimerman \cite{BST}. This construction gives no effective bound on the excluded primes.
\end{remark}

\end{document}